\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Strictly positive local weights with a uniform transfer-matrix gap on cubes and no common gap on long slices},pdfauthor={Reperta Laboratory, Jehu Lara}}
\title{Strictly positive local weights with a uniform transfer-matrix gap\\ on cubes and no common gap on long slices}
\author{Reperta Laboratory \and Jehu Lara}
\date{27 December 2026\\[2pt]{\small Version 1.1 (version 1.0: 25 December 2026)}}
\begin{document}
\maketitle
\begin{abstract}

One inequality between partition functions on a single periodic box is known to imply a transfer-matrix gap that is uniform in the volume. SYLforge (12 December 2026) showed that the converse fails for a nearest-neighbour model with weights 0 and 1, and left strictly positive weights as a separate question. For every $D\ge3$ we give a nearest-neighbour model with fixed, strictly positive weights such that the gap is bounded below on all cubic slices and the vacuum free-energy excess tends to $\log k>0$, while \textbf{no gap is common to all slices}: some slice $L\times N^{D-2}$ has gap below $m$, for every $m>0$ and large $N$. For $D=4$ the one-box inequality fails on every even cube. So the question is answered on cubes and stays open on all slices. When different types cannot meet, the model is exactly solvable and the reason is visible: a single layer loses its order when it becomes long, the known crossover from cube to cylinder between coexisting phases. For strictly positive weights this is our explanation, not part of the theorem: the proof does not say which levels approach each other. Both statements are proved in Lean 4, except the elementary volume bound (V) on the excess, proved only on paper. The model is fine-tuned and its defect weight is extremely small. We add a model with weights 0 and 1 in which no local observable of the vacuum sees the obstruction, and a sharper form of SYLforge's converse. These are lattice results at fixed parameters; they say nothing about the continuum limit and prove no gap for Yang--Mills theory.

\end{abstract}

\medskip
\noindent\fbox{\parbox{0.965\textwidth}{\small\textbf{How this was written and checked.} The statements, proofs, programs and text were produced by an AI system (Claude, Anthropic) under the direction of the second author. \textbf{No human expert has checked the proofs or the formal statements.} Theorems 1 and 4 are proved in Lean~4 with no hypothesis left, except the elementary property (V) (Section~5); Theorem~2 is not formalized, and Theorem~3 only in an abstract form. Several sessions of the same AI model re-derived most proofs and found no error, which is not an independent check. A different AI model (GPT-6.3 Astra, OpenAI) read a Spanish version of the proof of Theorem~1, found five repairable gaps and judged that the theorem stands after repair; it has not read this text.}}

\section*{\texorpdfstring{1. The model, the mechanism and the results}{1. The model, the mechanism and the results}}\addcontentsline{toc}{section}{1. The model, the mechanism and the results}

\subsection*{\texorpdfstring{1.1 The model}{1.1 The model}}\addcontentsline{toc}{subsection}{1.1 The model}

A site of the periodic box $n=(n_1,\dots,n_D)$, $V=\prod n_i$, carries a type $\tau\in\{1,\dots,D\}$ and a colour $c\in\{1,\dots,k\}$, $k\ge2$. A bond in direction $i$ has weight

\begin{itemize}
\item $1$ if both types are $i$;
\item $u$ if both types are the same $\tau\ne i$ and the colours are equal, and $v$ if the colours differ;
\item $q$ if the types differ.

\end{itemize}
Here $u>v>0$ and $q>0$. If all sites have type $j$, colours interact only inside the layers perpendicular to $j$, and each layer is a $(D-1)$-dimensional Potts model with $k$ colours. The estimates use the weights only through

\[\epsilon'=\max\Big\{\frac v{u-v},\ \frac q{\sqrt{u-v}},\ \frac q{u-v}\Big\}.\tag{0}\]

Two cases to keep in mind: $u=1$, $v=q=\epsilon$; and $k=2$, $u=e^\beta$, $v=e^{-\beta}$, $q=1$, which for $D=3$ is the discrete compass model of Canossa, Pollet and Liu.

Let $A$ be a slice, the box of all sides but one, and let $T_A$ be its symmetric transfer matrix, with eigenvalues $\lambda_0\ge\lambda_1\ge\dots$. The \textbf{gap} on $A$ is $\log(\lambda_0/\lambda_1)$. With $\varphi=\log Z$, $f=\inf_n\varphi/V$ and $\psi=\varphi-fV\ge0$, the \textbf{excess} is $E(A)=\log\lambda_0-f|A|\ge0$, and

\[\psi(t,A)=tE(A)+\log(1+\varepsilon(t;A)),\qquad \varepsilon(t;A)=\sum_{i\ge1}(\lambda_i/\lambda_0)^t.\tag{1}\]

We use two properties: \textbf{(P)} $Z(n)$ is invariant under permutations of the sides and equals $\operatorname{Tr}T_A^{\,n_i}$ for each direction $i$, with $T_A\ge0$; \textbf{(V)} $0\le\psi\le C_1V$.

\textbf{The one-box test} ($D=4$, $N$ even) is

\[w:=2\varphi(\tfrac N2,N,N,N)-\varphi(N,N,N,N)\le\log1.01945 .\tag{4}\]

If it holds at one $N$, the gap is uniform on large slices (due to others, Section 1.6).

\subsection*{\texorpdfstring{1.2 The mechanism: the case $q=0$ is exactly solvable}{1.2 The mechanism: the case q = 0 is exactly solvable}}\addcontentsline{toc}{subsection}{1.2 The mechanism: the case $q=0$ is exactly solvable}

\textbf{Example 1.1 (SYLforge, December 2026; $u=1$, $v=q=0$).} The type is constant on the box and, for type $j$, the colour is a function of $x_j$ only. So $Z(n)=\sum_jk^{n_j}$ and $f=0$. Every $T_A$ has the simple eigenvalue $k$ (type ``time''), the eigenvalue $1$ with multiplicity $\sum_{j\ne t}k^{n_j}$, and otherwise $0$. The gap and $E(A)$ are $\log k$ on \textbf{every} slice. For $D=4$, $e^w=(k^{N/2}+3k^N)^2/(4k^N)\ge\frac94k^N$, so (4) never holds.

Now let $q=0$ but $v>0$. Types still cannot mix, but colours in a layer can. Fix the time direction $t$ and a slice $A$ with sides $n_j$, $j\ne t$. For $j\ne t$ let $\mu_{j,0}\ge\mu_{j,1}\ge\dots$ be the eigenvalues of the transfer matrix of the Potts model of one layer whose section is $A$ without the side $n_j$.

\textbf{Proposition 1.2.} \emph{For $u>v>0$ and $q=0$, $\lambda_0$ is simple and}

\[\text{gap}(A)=\min_{j\ne t}\ \log\sum_i\Big(\frac{\mu_{j,i}}{\mu_{j,0}}\Big)^{n_j}.\]

\emph{Proof.} $T_A$ is a direct sum over the types. For type $t$, bonds in time have weight 1, so the block has rank one. Its eigenvalue is the partition function $Z_P(A)$ of a single Potts layer on $A$. For type $j\ne t$, the slice splits into $n_j$ layers that do not see each other, so the block is the $n_j$-th tensor power of the Potts transfer matrix with section $A$ without $n_j$, and its largest eigenvalue is $\mu_{j,0}^{n_j}$. Reading $Z_P(A)$ along the axis $j$ gives $Z_P(A)=\sum_i\mu_{j,i}^{n_j}$. The Potts matrix is positive definite because $u>v$, so this is larger than $\mu_{j,0}^{n_j}$. Hence $\lambda_0=Z_P(A)$ is simple and $\lambda_1=\max_j\mu_{j,0}^{n_j}$. \hfill$\square$

\begin{itemize}
\item \textbf{Cubes.} The layer has dimension $D-1\ge2$. For small $v/u$ it is ordered: $\sum_i\mu_i^t=(k+o(1))\,e^{f_Pt}$ for $t=CN$ with any fixed $C$, where $f_P$ is $N^{D-2}$ times the Potts free energy per site (the torus formula for $k$ phases, or the proof of Proposition 2.1 with $q=0$ and the type fixed, applied to one layer). Using $C$ large, and then $C=1$ and $2$, one gets $(\mu_0e^{-f_P})^N\to1$, so the gap tends to $\log k$. It is the entropy of choosing the colour of one ordered layer.
\item \textbf{Long slices.} Fix $N$ and let one side $L$ grow. Along $L$ the layer is a one-dimensional chain. Put $R=N^{D-2}$ and $\rho=1-(v/u)^R$. Then $\mu_1\le\rho\mu_0$: the matrix is $v^R$ times a rank-one matrix plus a matrix with entries between $0$ and $\rho$ times the original ones; use Weyl's inequality and Perron--Frobenius. With $r_i=\mu_i/\mu_0$ for this chain and $S_N=\sum_{i\ge1}r_i^N$, for $L\ge N$ the gap on $L\times N^{D-2}$ is at most $\sum_{i\ge1}r_i^L\le\rho^{L-N}S_N$, and it is below $m$ as soon as
\end{itemize}

\[L>N+\Big(\frac uv\Big)^{R}\log\frac{S_N}m\qquad(S_N\ge m).\]

For small $v/u$, $S_N\to k-1$ as $N\to\infty$, by the previous point.
\begin{itemize}
\item \textbf{The true length is shorter.} $(u/v)^R$ is only an elementary bound. For $k=2$ and small $v/u$, Theorem B of Borgs and Imbrie gives the correlation length of such a layer: $\frac12e^{\sigma R}(1+o(1))$ if $D\ge4$, and a constant times $N^{1/2}e^{\sigma N}$ if $D=3$, where $\sigma$ is the surface tension. For $D=3$, $k=2$, $e^\sigma=\frac uv\cdot\frac{u-v}{u+v}$ (Onsager), which is $10/3$ and not $5$ for $v/u=0.2$.
\item \textbf{The minimum in Proposition 1.2 is at the longest side.} By (3) below for one layer, with time to infinity, $\frac1n\log\mu(n)$ does not increase in $n$, where $\mu(n)$ is the largest eigenvalue for a section with one side $n$ and the others fixed. If $n_j\ge n_l$ this gives $n_j\log\mu_{j,0}\ge n_l\log\mu_{l,0}$, and the gap is $\log Z_P(A)-\max_jn_j\log\mu_{j,0}$.

\end{itemize}
For $D=3$, $k=2$, $v/u=0.2$ ($\log2=0.693147$; floating point, \texttt{programas/\allowbreak rigido\_\allowbreak q0.\allowbreak py}):

\begin{center}\small\begin{tabular}{llll}\hline
\textbf{$N$} & \textbf{Gap on $N\times N$} & \textbf{Gap on $10^4\times N$} & \textbf{First $L$ with gap below $0.1$}\\\hline
4 & 0.683407 & $<10^{-6}$ & 460\\
6 & 0.692145 & 0.034714 & 6 737\\
8 & 0.693047 & 0.575759 & 89 939\\
10 & 0.693137 & 0.683337 & 1 142 247\\
\hline\end{tabular}\end{center}

This is the crossover from cube to cylinder at a first-order transition, here inside one layer. For a fixed finite number of phases Borgs and Imbrie control the first eigenvalues of the transfer matrix on $L\times\dots\times L\times t$ rigorously at low temperature, and find the crossover at a length exponential in the area of the cross-section, as Privman and Fisher had predicted.

\subsection*{\texorpdfstring{1.3 The theorems for strictly positive weights}{1.3 The theorems for strictly positive weights}}\addcontentsline{toc}{subsection}{1.3 The theorems for strictly positive weights}

With $q=0$ some weights vanish. With $q>0$ types mix, and at fixed $q$ the number of places where they can mix grows with $N$, so the exact solution does not extend by perturbing in $q$ on a fixed box. The next theorems say that both halves of the picture survive with fixed, strictly positive weights.

\textbf{Theorem 1 (cubes).} Let $D\ge3$, $k\ge2$, $u>v>0$, $q>0$. There is $\epsilon_0>0$, depending only on $D$ and $k$, such that if $\epsilon'\le\epsilon_0$, then (P) and (V) hold, and:

\begin{enumerate}
\item there is $m>0$ such that the gap is $\ge m$ on every cubic slice, and it is $\ge\frac12\log k$ on all large cubic slices;
\item $E(N^{D-1})\to\log k$;
\item if $D=4$, the test (4) fails for every even $N$.

\end{enumerate}
\textbf{Theorem 4 (long slices).} With $\epsilon_0$ as above, for each $m>0$ there is a constant $K$, depending only on $D$, $k$ and $m$, such that if $\epsilon'\le\epsilon_0$ then for every large $N$ and each choice of the long axis some slice $L\times N^{D-2}$ with

\[N\le L\le K\,(u/v)^{N^{D-2}}\tag{4'}\]

has gap below $m$. In particular no $m>0$ is a gap for all slices.

For this model the restriction to cubes is therefore necessary. For $q=0$, Proposition 1.2 shows the cause: on cubes the gap is the colour entropy $\log k$ of one ordered layer, and it is lost when one side is much longer than the correlation length of a layer. For $q>0$ we expect the same but have not proved it. The proof of Theorem 4 is by contradiction and does not identify the levels that approach each other. What Theorem 4 adds to the known crossover is strictly positive weights with fixed parameters while $N\to\infty$, and a proof checked in Lean.

\subsection*{\texorpdfstring{1.4 Scope}{1.4 Scope}}\addcontentsline{toc}{subsection}{1.4 Scope}

\begin{itemize}
\item \textbf{Sizes.} The proof needs absurdly small $\epsilon'$: with the condition used in Lean and $k=2$, about $10^{-168}$ for $D=3$ and $10^{-610}$ for $D=4$. For the compass model this is $\beta\ge776$ and $\beta\ge2820$. In Theorem 4, $K$ and the smallest $N$ (which depends on $m$ and the weights) are not explicit; we do not prove that the gap survives up to lengths of order (4'). \emph{Observation, without proof here:} splitting the levels by the colour charge of each layer, a companion note obtains on paper that the gap is $\log k+O(1/N)$ on every slice with shortest side $N$ and at most $k^N/N$ sites, not only $\ge\frac12\log k$ on cubes. It has been re-derived only by other sessions of the same model.
\item \textbf{Fine tuning.} The model relies on a symmetry: permuting the colours of type $j$ in a single layer perpendicular to $j$ changes no weight. \emph{Observation, without proof here:} if a bond in the direction of the common type gets weight $1+\eta$ when the colours agree, a companion note finds that for every $\eta>0$ and $\epsilon$ small enough depending on $\eta$ the gap on cubes tends to 0. We have not proved stability among perturbations that keep the symmetry.
\item \textbf{What stays open.} The gap is uniform on cubes only, so the question of SYLforge is not settled when the gap is required on all large slices. The weights depend on the direction of the bond, the model has many infinite-volume Gibbs states, and it is not a gauge theory.

\end{itemize}
\subsection*{\texorpdfstring{1.5 Two further results}{1.5 Two further results}}\addcontentsline{toc}{subsection}{1.5 Two further results}

\textbf{The sheet model.} Each site has a type $j\in\{1,\dots,D\}$, equal at neighbouring sites. In every layer perpendicular to $j$ there is a $\mathbb Z_2$ field on the links of the layer, with all plaquettes of the layer flat. The weight is $1$ if these rules hold and $0$ if not. The rules have finite range and are symmetric under permuting the axes together with the types.

\textbf{Theorem 2 (local observables may see nothing).} Let $D\ge3$.

\begin{enumerate}
\item $Z(n)=2^V\sum_j(2^{D-2})^{n_j}$; (P) and (V) hold, with $f=\log2$.
\item On \textbf{every} slice $\lambda_0$ is simple, and the gap and $E(A)$ are both $(D-2)\log2$.
\item In the vacuum of a slice, the fields on the links inside two disjoint boxes that do not wrap are exactly independent, and their law does not depend on the holonomy.
\item There are exactly $D$ extremal infinite-volume Gibbs states, one for each type.
\item For $D=4$, $e^w\ge\frac94\,4^N$, and (4) never holds.

\end{enumerate}
So decay of correlations in the vacuum does not repair the converse. The formula for $Z$ is that of Example 1.1 with $k=2^{D-2}$. An abstract version, a sheet factor ``that no field sees'' by convention, is in the repository of arhancanli; what we add is a finite-range lattice model in which the invisibility is proved.

\textbf{Theorem 3 (a converse with a margin).} Let $D=4$, $m>0$, $0<\delta\le1$, $s\le X$ integers. Suppose every slice with sides in $[s,X]$ has gap $\ge m$ and $E(A)\le S:=(1-\delta)m$. Put $C_*=4(\log2+ms)+C_1s^4$ and $C'=m(s+1)+C_*$. For even $N$ with $2s\le N\le X$,

\[w\le2\Big[\frac{2N^2S}{X-1}+\frac{e^{C'-\delta mN/2}}{1-e^{-\delta m/2}}+e^{C'-\delta mN}\Big].\]

Hence (4) holds for some $N$ of order $s^4$ once $X$ is of order $s^8$, with constants depending on $m,\delta,C_1$.

SYLforge's Theorem 2 has the same conclusion from a gap on all large slices and $\liminf_N\psi(N^D)/N=0$. Theorem 3 replaces the vanishing excess by a bound below the gap, needs a finite window and gives constants. By Example 1.1, where $E=m$, the margin $\delta>0$ cannot be dropped.

\subsection*{\texorpdfstring{1.6 Relation to other work}{1.6 Relation to other work}}\addcontentsline{toc}{subsection}{1.6 Relation to other work}

\textbf{One-box tests and their converse.} That such tests are sufficient is due to others: OpenAI's manuscript on the periodic Haldane chain (September 2026), Grover, R\'emondière, and Claude operated by J. Ospina. Example 1.1 is in SYLforge's note \emph{A transfer gap with residual entropy}, in every dimension, as a counterexample to a conjecture of Ospina and Claude; we found it independently and later. The same note proves that a box test at some size is equivalent to a gap on all large slices with $\liminf_N\psi(N^D)/N=0$, and says that strictly positive weights remain separate. He (13 December 2026) announced a counterexample with a unique vacuum in $D=2$, extended to $D\ge3$ by copies in planes, also with hard constraints; we read only the abstract. The file of arhancanli has Example 1.1 for $k=2$, a bound that turns a uniform gap with a failing test into exponentially many levels, and a model with positive couplings whose torus vacuum is degenerate in the limit, so it is not an instance of Theorem 1. His file on the box number (22 December 2026) puts an independent two-dimensional Ising model with $K>K_c$ on every lattice plane: finite positive couplings, homogeneous, isotropic and reflection positive, with excess growing like $12n^2\log2$. There the layers are added up independently, and by our own count the planes that contain the time direction have an exponentially small gap on cubes, so the gap hypothesis fails; here a single type fills the whole box, and that is why the type ``time'' keeps a single eigenvalue. Converses with an extra hypothesis are in Tasaki's exposition, in the text of Ospina and Claude, and in Ursachi and R\'emondière.

\textbf{A gap on all slices.} The preprint [G24], by the same AI model as this text, proves that for $D\ge3$ and one symmetric, strictly positive and positive definite weight on all bonds, a gap on \textbf{all} slices with large sides together with a bounded excess on cubes makes $E$ decay exponentially. Theorem 1 does not contradict it: here that hypothesis fails, by Theorem 4 (and the weights depend on the direction).

\textbf{Quantum chains.} For translation-invariant finite-range chains Li and Zou prove that a unique ground state and a uniform gap on all large rings make the finite-size energy correction exponentially small. This does not conflict with Example 1.1, whose vacuum $k^{-1/2}\sum_c|c,\dots,c\rangle$ has correlations that do not decay.

\textbf{Finite-size scaling.} The torus formula for finitely many phases is due to Borgs and Koteck\'y and to Borgs and Imbrie. Borgs and Imbrie also give the first eigenvalues for a box with one long side and the crossover length; they note that the torus formula needs a volume that is not exponential in the shortest side. They treat a fixed number of phases, and in their setting the levels of the phases already approach each other on cubes. Mueller, Janke and Johnston study degeneracies exponential in the side on cubes.

\textbf{Compass models and residual entropy.} Flipping whole lines or layers at no cost is the basic symmetry of compass models. Mishra et al. sum the colours of a model in $D=2$ exactly and obtain an extra term $\log(1+\tanh^L\beta J)$ for each full row, which is our colour factor for one-dimensional layers. Canossa, Pollet and Liu simulate the $D=3$ models of this family. Grouping ground states into classes with an entropy factor, as in Section 2, is the idea of Gruber and S\"ut\H{o}. Pietig and Wegner give a Peierls argument for gonihedric models, where flipping a layer costs nothing. We did not find a statement about a transfer-matrix gap in these papers.

\textbf{What we looked for.} We did not find Theorem 1, Theorem 4, the lattice model of Theorem 2 with proved invisibility, or the three points that Theorem 3 adds to SYLforge's converse. The search (23 to 25 December 2026) was incomplete: it used web, arXiv, Hexagon and GitHub queries and the repositories named above, and Semantic Scholar refused our queries.

\section*{\texorpdfstring{2. Proof of Theorem 1}{2. Proof of Theorem 1}}\addcontentsline{toc}{section}{2. Proof of Theorem 1}

\textbf{Positivity.} Let $s=u+(k-1)v$. \emph{The bond matrix is $\ge0$ if and only if}

\[u\ge v,\qquad s\ge kq,\qquad s+(D-2)kq\ge(D-1)kq^2 .\]

Indeed, on vectors whose colour sum vanishes in each type it acts as $0$ (type $i$) and $u-v$ (other types). On the $D$ vectors that are constant in the colours it is the matrix with diagonal $k,s,\dots,s$ and all other entries $kq$. The last two conditions say that this matrix is $\ge0$: $s-kq$ is its value on vectors supported off $i$ with zero sum, and the other two-dimensional block has positive trace and determinant $k(s+(D-2)kq-(D-1)kq^2)$. If $\epsilon'\le1/(Dk)$ all three hold, for every $q>0$, because $q\le\epsilon'(u-v)$, $q^2\le\epsilon'^2(u-v)$ and $u-v\le s$. For $u=1,v=q=\epsilon$ and for the compass case they hold for all $\epsilon<1$ and all $\beta>0$. So (P) holds. All weights lie between two positive constants, so (V) holds.

Without a condition of this kind $T_A\ge0$ can fail. For $D=3$, $k=2$, $u=3$, $v=1$, $q=\frac32$ ($\epsilon'\approx1.06$) take the function on the states of a bond in direction $i$ that is $-3$ on type $i$ and $1$ on the other types. Its quadratic form is $-8$. The trace of the bond matrix is positive, so it has eigenvalues of both signs, and then so do its tensor powers and $T_A$ on every slice.

Fix $\tau_0\ge\max\{6\log k,\log(2\cdot3^D)\}$ and assume, with $\epsilon'$ from (0),

\[a:=2^D\,D\,k\,\epsilon'^{\,1/3^D}\le e^{-(5+2D\log3+\tau_0)}.\tag{5}\]

\textbf{Proposition 2.1.} Let $N=\min n_i\ge12$ and $\theta=Ve^{-\tau_0N/3}\le\frac12$. Then

\[\Big|Z(n)e^{-fV}-\sum_jk^{n_j}\Big|\le10\,\theta\sum_jk^{n_j}.\]

\subsection*{\texorpdfstring{2.1 Summing the colours}{2.1 Summing the colours}}\addcontentsline{toc}{subsection}{2.1 Summing the colours}

For a bond in direction $i$ between sites of the same type $s\ne i$, write the weight as $(u-v)\mathbf 1[\text{same colour}]+v$, and call the bond \emph{open} or \emph{closed} accordingly. Summing over colours, $Z=\sum_{\tau,\omega}(\text{weights})\,k^{\kappa(\tau,\omega)}$, where $\kappa$ is the number of components of the graph of open bonds. Each component lies in one layer perpendicular to its type.

A bond is \emph{bad} if it joins different types or is closed. Extract $(u-v)^{(D-1)V}$, splitting each bond equally between its ends: a site of type $s$ accounts for its $D-1$ directions $\ne s$. Then good bonds have weight 1. A closed bond has weight $v/(u-v)$, and a bond between different types has weight $q/\sqrt{u-v}$ or $q/(u-v)$, according to whether one of the types is the direction or not. So bad bonds have weight $\le\epsilon'$. Nothing else about $u,v,q$ is used below. The configurations without bad bonds are the $D$ constant types; type $j$ has $\kappa=n_j$.

\subsection*{\texorpdfstring{2.2 Contours}{2.2 Contours}}\addcontentsline{toc}{subsection}{2.2 Contours}

``$*$-neighbours'' are sites at distance 1 in the maximum norm. Let $B$ be the set of sites $x$ whose box $x+\{-1,0,1\}^D$ contains a bad bond. \emph{Contours} are the $*$-components of $B$ with the types and bond states on them. Both ends of a bad bond lie in one contour, and one bad bond puts at most $3^D$ sites in $B$. So a contour $Y$ has at least $|Y|/3^D$ bad bonds. A contour is \emph{small} if its diameter is $\le N/3$. It then lies in a box that does not wrap the torus. It has a well-defined exterior; the other $*$-components of its complement are its interiors, and $V(Y)$ is the support with the interiors.

\textbf{Lemma 2.2.} Let $S\subset\mathbb Z^D$ be finite and $*$-connected, and $I$ a $*$-component of its complement. The set $\partial I$ of sites of $I$ that are $*$-neighbours of $S$ is $*$-connected.

(Results of this kind are known: see Tim\'ar, Lemma 2 and Theorem 3, for general graphs. Here is a direct proof in the same spirit.)

\emph{Proof.} Otherwise $\partial I=A\sqcup A'$ with no $*$-edge between them. Joining paths inside $S$ and inside $I$ gives a cycle that uses exactly one edge between $S$ and $A$ and exactly one between $S$ and $A'$. Every cycle of the $*$-graph of $\mathbb Z^D$ is a sum mod 2 of triangles. Consider a triangle containing an edge $(s,b)$, $s\in S$, $b\in A$, and let $v$ be its third vertex. If $v\in S$, then $(v,b)$ is another $S$--$A$ edge. Otherwise $v\in I$, being a neighbour of $b$; it is a neighbour of $s$ and $b$, so $v\in A$ and $(s,v)$ is another $S$--$A$ edge. So each triangle has an even number of $S$--$A$ edges, but the cycle has one. \hfill$\square$

Two $*$-neighbours outside $B$ have the same type. By Lemma 2.2 each interior of a small contour, and its exterior, has a well-defined boundary type.

\textbf{Lemma 2.3 (additivity).} Let $D\ge3$. Let $W$ be a set in a box that does not wrap, such that the sites at $*$-distance 1 from $W$ have type $j$ and only good bonds. Let two configurations agree outside $W$, one of them being the type-$j$ ground state in $W$. Then the difference of their $\kappa$ depends only on the configuration in $W$.

\emph{Proof.} Components of types $\ne j$ that differ lie inside $W$. For type $j$, take a layer $P$ perpendicular to $j$, of dimension $D-1\ge2$. Let $F$ be the set of bonds of $P$ that are not open bonds between type-$j$ sites. In $P\setminus F$ the sites of other types are isolated components, and the change in their number is determined by $W$. So it suffices to treat the total number of components of $P\setminus F$. That number minus one is the $\mathbb Z_2$-dimension of the space of cuts supported in $F$. A 1-cochain is a cut iff it sums to 0 on every cycle. For the modified configuration $F=F_{\rm out}\sqcup F_W$, where bonds of $F_W$ have both ends in $W$ and those of $F_{\rm out}$ have no end in $W$ or next to it. So no unit square meets both. Let $u=u_1+u_2$ be a cut split accordingly. The bonds of a layer next to $W$ are good, hence open and not in $F$. On each square one of the two parts vanishes, so $u_1$ and $u_2$ both sum to 0 on squares. Every cycle of $P$ is a sum of squares and straight loops (a cochain that vanishes on both can be integrated one coordinate at a time; this is \texttt{Toro.\allowbreak integra} in the Lean files), which can be chosen away from $W$. So $u_2$ is a cut, and hence $u_1$ is. The space is a direct sum, and the dimension coming from $F_W$ depends only on $W$. \hfill$\square$

\emph{Remark.} This is the delicate point. A ring of defects around the neck of another contour separates colours in a layer although the two contours do not touch. For $D=2$ layers are lines, and the lemma fails.

For a small contour $Y$ with exterior type $j$, let $\kappa_Y$ be $\kappa$ of the configuration with $Y$, exterior $j$ and each interior filled with its own ground state, minus $n_j$. The reference is the ground state $j$ on the whole torus, so the factor $k$ per layer of an interior of another type is already in $\kappa_Y$. Every layer keeps its exterior component, and every new component contains a site of $Y$: if no bad bond touches a component, all bonds within its layer that start at its sites are open, so it is a full layer. So $0\le\kappa_Y\le|Y|$. Let $w(Y)=k^{\kappa_Y}\prod_{\rm bad}(\text{weights})$. Apply Lemma 2.3 to the sets $V(Y)$, innermost contours first. The weight of a configuration with only small contours and exterior type $j$ is $k^{n_j}\prod_Yw(Y)$. The only constraints are that supports are at $*$-distance $\ge2$ and that types match. Summing over types and bond states on a fixed support $S$, $\sum_Yw(Y)\le a^{|S|}$.

\subsection*{\texorpdfstring{2.3 Interiors of another type, step by step}{2.3 Interiors of another type, step by step}}\addcontentsline{toc}{subsection}{2.3 Interiors of another type, step by step}

Everything here is in $\mathbb Z^D$. For a contour $Y$ in $\mathbb Z^D$, $\kappa_Y$ is computed on any torus in which $Y$ is small. The value does not depend on the torus: in the proof of Lemma 2.3 the cuts supported in $F_W$ are tested only on squares, because the loops avoid $W$. For a finite set $\Lambda$ whose complement in $\mathbb Z^D$ is $*$-connected (and so infinite; otherwise a contour could surround a hole) let $\partial\Lambda$ be the sites of $\Lambda$ that are $*$-neighbours of its complement, and $\Lambda^\circ=\Lambda\setminus\partial\Lambda$. Let $Z_j(\Lambda)$ be the sum over families of contours with exterior type $j$ and supports in $\Lambda^\circ$, without the ground-state factor. The empty family counts 1, so $Z_j(\Lambda)\ge1$.

\textbf{Step a.} \emph{Let $I=\mathrm{Int}_mY$ have boundary type $j_m$. The configurations inside $I$ compatible with $Y$ are the families counted by $Z_{j_m}(I)$, and every contour in them has its interiors in $I$ and $|V|<|V(Y)|$.} A contour in $I$ that meets $\partial I$ would be next to $Y$, and the two would be one contour; that is why $\partial I$ is excluded. The complement of $I$ is $*$-connected and infinite, because it consists of $Y$, its exterior and its other interiors, all next to $Y$. So it lies in the exterior of every contour contained in $I^\circ$.

\textbf{Step b.} \emph{Put $K_j(Y)=w(Y)\prod_mZ_{j_m}(\mathrm{Int}_mY)/Z_j(\mathrm{Int}_mY)$. Then $Z_j(\Lambda)=\sum\prod K_j(Y)$ over families of contours with exterior type $j$ and supports in $\Lambda^\circ$ at mutual $*$-distance $\ge2$.} Now no matching of types is required. Removing the outermost contours gives $Z_j(\Lambda)=\sum_{\rm outermost}\prod_Yw(Y)\prod_mZ_{j_m}(\mathrm{Int}_mY)$. In the sum on the right-hand side of the claim, group by the outermost contours; those inside $\mathrm{Int}_mY$ sum to $Z_j(\mathrm{Int}_mY)$ by induction on $|\Lambda|$, and this cancels the denominator.

\textbf{Lemma 2.4.} $\sum_{Y:\,\mathrm{supp}Y=S}K_j(Y)\le(ea)^{|S|}$ for every $j$ and $S$.

The proof is by induction on $v=|V(Y)|$, which depends only on $S$. Assume the bound for all supports with smaller volume and all types.

\textbf{Step c (counting).} There are at most $(e3^D)^r$ $*$-connected sets of $r$ sites through a given site.

\textbf{Step d (Koteck\'y--Preiss).} \emph{Take the gas of contours of exterior type $j$ and volume $<v$, with weights $K_j\ge0$. Its cluster expansion converges and $\sum_{X\ni x}|\phi_j(X)|e^{\tau_0\|X\|}\le1$, with $\|X\|$ the sum of the sizes of the supports.} (The theorem bounds the clusters incompatible with a polymer; for the sum over $X\ni x$ add a fictitious polymer $\{x\}$ of weight 0.) By (5), $ea\le e^{-4}3^{-2D}e^{-\tau_0}$. With Step c and the induction hypothesis,

\[\sum_{S'\ni x}(ea)^{|S'|}e^{(\tau_0+1)|S'|}\le\sum_{r\ge1}(e3^D\cdot e^{-3}3^{-2D})^r=\sum_{r\ge1}(e^{-2}3^{-D})^r\le0.14\cdot3^{-D}.\]

A support $S$ is incompatible with those that meet its $*$-neighbourhood, of at most $3^D|S|$ sites. So the sum over incompatible supports is at most $0.14|S|\le|S|$, which is the criterion with the function $|S|$.

\textbf{Step e (equal pressures).} \emph{Let $p_j$ be the pressure per site of the gas of Step d in $\mathbb Z^D$. Then $p_1=\dots=p_D$; call it $p$.} Exchanging the axes $j$ and $j'$ together with the types $j$ and $j'$ maps the first gas to the second. It keeps $w$, the volumes and the cut-off $v$. This is the only place where the symmetry of the model enters, and the reason why no type is unstable.

\textbf{Step f (surface terms).} \emph{For $I=\mathrm{Int}_mY$ and every $j$, $|\log Z_j(I)-p|I||\le e^{-\tau_0}|\partial I|$.} By Step a all contours in $I$ have volume $<v$. Share the value of each cluster equally among the sites of its support, which is $*$-connected. Then $\log Z_j(I)$ keeps from $p|I|$ exactly the clusters contained in $I^\circ$. A cluster that meets $I$ and is not contained in $I^\circ$ contains a site of $\partial I$. The sum over those clusters is at most $e^{-\tau_0}$ per site of $\partial I$, since $\|X\|\ge1$.

\textbf{Step g (conclusion).} The sets $\partial\mathrm{Int}_mY$ are disjoint and next to $S$, so $\sum_m|\partial\mathrm{Int}_mY|\le3^D|S|$. By Steps e and f the product of the ratios in $K_j(Y)$ is at most $\exp(2\cdot3^De^{-\tau_0}|S|)\le e^{|S|}$, because $e^{\tau_0}\ge2\cdot3^D$. With $\sum_Yw(Y)\le a^{|S|}$ from 2.2 this gives the bound for $S$. A support without interiors has $K_j=w$ and starts the induction. \hfill$\square$

After the induction the cut-off can be removed: Steps d--f hold for the gas of all contours, with its pressure $p$. This is the $p$ of the next section.

\subsection*{\texorpdfstring{2.4 The torus, step by step}{2.4 The torus, step by step}}\addcontentsline{toc}{subsection}{2.4 The torus, step by step}

This is the part of the proof that depends on most other parts, so it is written as a chain. Each step says what it uses. It can be read with Sections 2.1--2.3 taken as given.

\textbf{Inputs.}

\begin{itemize}
\item \textbf{(I1)} $Z=(u-v)^{(D-1)V}\sum(\prod_{\rm bad}\text{weights})\,k^{\kappa}$, over types and bond states; a good bond counts 1, a bad one at most $\epsilon'$ (2.1).
\item \textbf{(I2)} Contours are the $*$-components of $B$. Both ends of a bad bond are in the same contour, and $Y$ has at least $|Y|/3^D$ bad bonds. If $x\notin B$, all bonds in the box $x+\{-1,0,1\}^D$ are good, so all sites of that box have the type of $x$ (2.2).
\item \textbf{(I3)} Lemma 2.2: the boundary of a component of the complement of a finite $*$-connected set in $\mathbb Z^D$ is $*$-connected.
\item \textbf{(I4)} Lemma 2.3: additivity of $\kappa$. Its exterior is arbitrary; only the sites next to $W$ must have one type and good bonds, and $W$ with those sites must not wrap.
\item \textbf{(I5)} Lemma 2.4 and Koteck\'y--Preiss: $K_j\ge0$, $\sum_{\mathrm{supp}Y=S}K_j(Y)\le(ea)^{|S|}$, and $\sum_{X\ni x}|\phi_j(X)|e^{\tau_0\|X\|}\le1$ for the clusters. The pressure $p$ in $\mathbb Z^D$ does not depend on $j$, and $p\ge0$ because every $Z_j(\Lambda)\ge1$.
\item \textbf{(I6)} (5), $\tau_0\ge\log(2\cdot3^D)$, $N\ge12$, $\theta=Ve^{-\tau_0N/3}\le\frac12$.

\end{itemize}
A contour is \emph{small} if its diameter in the torus maximum distance is $\le N/3$, and \emph{large} otherwise. A large contour has more than $N/3$ sites, because its projection to some axis is a connected set of diameter $>N/3$.

\textbf{A. Geometry of small contours}

\textbf{Step 1.} \emph{A small contour $Y$ lies in a box with at most $N/3+1$ sites per side; $V(Y)$ lies in the same box, and $V(Y)$ with its $*$-neighbours occupies at most $N/3+3<N$ coordinates per axis.} Uses: the definition. A connected subset of a cycle that is not contained in an arc of $\le N/3+1$ sites has diameter $>N/3$. The complement of the box is connected, so it lies in one component of the complement of $Y$, called the exterior. So (I3) and (I4) apply to $V(Y)$.

\textbf{Step 2.} \emph{Let $\mathcal S$ be small contours, none inside another. Then the sets $V(Y)$ are at $*$-distance $\ge2$, and the sites next to $V(Y)$ are not in $B$ and in no other $V(Y')$.} Uses: (I2). A site next to $V(Y)$ is next to $Y$ and outside it, so it is not in $B$. If it were in an interior of $Y'$, its neighbour in $Y$ would be in the same interior, and $Y$ would be inside $Y'$.

\textbf{B. Small contours only}

\textbf{Step 3.} \emph{If all contours are small, the sites outside all $V(Y)$ have one type $j$.} Uses: Steps 1, 2, (I2), (I3). A $*$-path that enters $V(Y)$ can be rerouted along the exterior boundary of $V(Y)$, which is $*$-connected and avoids the other $V(Y')$. So the remaining set is $*$-connected and has no site of $B$.

\textbf{Step 4.} \emph{The weight of such a configuration is $k^{n_j}\prod_Yw(Y)$.} Uses: Step 1, (I4). Erase the contours one by one, innermost first, filling $V(Y)$ with the ground state of its exterior. Each time the interiors are already ground states, so $\kappa$ drops by exactly $\kappa_Y$.

\textbf{Step 5.} \emph{The sum over these configurations with exterior type $j$ is $(u-v)^{(D-1)V}k^{n_j}e^{p_T^{(j)}V}$ with $|p_T^{(j)}-p|\le2\theta/V$.} Uses: Step 4, (I5). By the rewriting of 2.3 the sum is a gas of small contours with weights $K_j$. A cluster with $\|X\|<N/3$ is connected and does not wrap, so it is the same on the torus and in $\mathbb Z^D$. The others change the logarithm by at most $\theta$ on each side. The index $j$ is needed when the sides differ.

\textbf{C. With large contours}

Let $\mathcal Y\neq\emptyset$ be the family of large contours with their types and bond states, and $R$ a $*$-component of the complement of $\bigcup\mathcal Y$. A large contour may wrap in any number of directions; nothing below uses an interior or exterior of it.

\textbf{Step 6.} \emph{Every small contour $Y$ lies in one $R$, and $V(Y)\subset R^\circ$.} Uses: Step 1. No large contour is inside $V(Y)$, because it would have diameter $\le N/3$. So $V(Y)$ does not meet $\mathcal Y$. A site of $V(Y)$ next to a large contour would put that contour next to $Y$ or in an interior of $Y$.

\textbf{Step 7.} \emph{The part of $R$ outside the sets $V(Y)$ of its small contours is $*$-connected, contains $\partial R$ and has one type $j_R$. This type is determined by $\mathcal Y$.} Uses: Steps 2, 6, (I2), (I3). Rerouting is as in Step 3; by Step 6 the detour stays in $R$. A site of $\partial R$ is not in $B$ and has a site of $\mathcal Y$ in its box, so the two have the same type. It is necessary to remove the sets $V(Y)$ and not only the supports, since the interior of a shell may have another type.

\textbf{Step 8.} \emph{Let $\kappa_{\mathcal Y}$ be $\kappa$ of the configuration with $\mathcal Y$ as given and each $R$ filled with the ground state $j_R$. Then $\kappa=\kappa_{\mathcal Y}+\sum_Y\kappa_Y$ over the small contours.} Uses: Steps 1, 6, (I4), which allows any exterior, including large contours that wrap. Erase as in Step 4.

\textbf{Step 9.} \emph{$\kappa_{\mathcal Y}\le n_j+\sum_{\mathcal Y}|Y|$ for some $j$.} Uses: (I2). In the filled configuration, let $K$ be a component with no site in $\mathcal Y$. Both ends of a bad bond are in $\mathcal Y$, so no bad bond touches $K$. All bonds at its sites are good, hence open within the layer, so $K$ is a full layer of the torus. Full layers of two different directions share a site, which would have two types. So all of them are perpendicular to one $j$ and there are at most $n_j$. Every other component contains a site of $\mathcal Y$. This is false before Step 8: closing all bonds at one distant site gives a component that is not a layer.

\textbf{Step 10.} \emph{For fixed $\mathcal Y$, the sum over small contours in $R$ is at most $\exp(p_T^{(j_R)}|R|+e^{-\tau_0}|\partial R|)$.} Uses: Steps 6, 7, (I5). It is the gas of Step 5 restricted to supports in $R^\circ$, with the same weights $K_{j_R}$ because $V(Y)\subset R^\circ$. Share the value of each cluster equally among the sites of its support. The clusters lost are those that meet $R$ and are not contained in $R^\circ$. Each is $*$-connected and so contains a site of $\partial R$. We compare with the torus gas because $R$ may wrap and its complement need not be connected.

\textbf{Step 11.} \emph{The product over all $R$ is at most $\exp(pV+2\theta+\frac12\sum_{\mathcal Y}|Y|)$.} Uses: Steps 5, 10, $p\ge0$, (I6). The sets $R$ are disjoint, so $\sum_R|R|\le V$. Each site of $\bigcup\partial R$ is next to a site of $\mathcal Y$, so $\sum_R|\partial R|\le3^D\sum_{\mathcal Y}|Y|$, and $3^De^{-\tau_0}\le\frac12$.

\textbf{Step 12.} \emph{The configurations with some large contour contribute at most $(u-v)^{(D-1)V}e^{pV+2\theta}(e^\theta-1)\sum_jk^{n_j}$.} Uses: Steps 8, 9, 11, (I2), (I6). By Step 7 the types $j_R$ give no extra sum. On a support $S$ there are at most $D^{|S|}2^{D|S|}$ types and bond states, the bad bonds give at most $\epsilon'^{|S|/3^D}$ and Step 9 gives $k^{|S|}$; with the factor of Step 11 each support costs at most $(ea)^{|S|}$. There are at most $(e3^D)^r$ connected supports of size $r$ through a site. By (5), all large supports together sum to at most $V\sum_{r>N/3}(e3^D\,ea)^r\le\theta$, and nonempty families to at most $e^\theta-1$.

\textbf{Step 13.} \emph{Proposition 2.1 holds.} Uses: Steps 5, 12. After division by $(u-v)^{(D-1)V}e^{pV}\sum_jk^{n_j}$ the error is at most $(e^{2\theta}-1)+e^{2\theta}(e^\theta-1)=e^{3\theta}-1\le10\theta$. Letting the box grow with $\theta\to0$ gives $f=(D-1)\log(u-v)+p$. \hfill$\square$

\textbf{Checks.} Steps 1--4, 6--9 and the counts in Step 11 are finite statements about one configuration. The program \texttt{contornos\_\allowbreak toro.\allowbreak py} tests them on 856 full configurations with sides 12 to 24, with contours that wrap, touch or nest; none failed, and three false variants fail as they should. This does not test Steps 5, 10, 12 and 13, which rest on (I5).

\subsection*{\texorpdfstring{2.5 The gap}{2.5 The gap}}\addcontentsline{toc}{subsection}{2.5 The gap}

Let $A=N^{D-1}$, $t=3N$ and $a_i=\lambda_ie^{-f|A|}/k$. $T_A$ has strictly positive entries, so $\lambda_0$ is simple. By Proposition 2.1 and $\tau_0\ge6\log k$, $\sum_ia_i^t=1+\eta_t$ and $\sum_ia_i^{2t}=1+\eta_{2t}$, where both $|\eta_t|$ and $|\eta_{2t}|$ are at most $\delta_N:=CN^Dk^{-2N}$. (The error term in Proposition 2.1 doubles from $t$ to $2t$; a common $C$ covers both.) Take $N$ large enough that $N\ge12$, $\theta\le\frac12$ for both boxes and $\delta_N\le\frac14$; for smaller $N$ Proposition 2.1 says nothing. From $\sum a_i^{2t}\le a_0^t\sum a_i^t$ we get $a_0^t\ge(1-\delta_N)/(1+\delta_N)$. So $\sum_{i\ge1}a_i^t\le3\delta_N$ and

\[(\lambda_1/\lambda_0)^{3N}\le5\delta_N.\]

The gap is therefore at least $\frac23\log k-O(\log N/N)$. The finitely many smaller cubes have a positive gap each, since $\lambda_0$ is simple. This proves point 1; the constant $m$ is not explicit. For point 2, $E(A)=\log k+t^{-1}\log a_0^t$. For point 3, Proposition 2.1 applies to the boxes with smallest side $N$ and $N/2$ (the latter for $N\ge24$) and gives $e^w\sim\frac94k^N\to\infty$. If (4) held for one $N$, Lemma 4.1 below would give it for all $2^iN$ (note $\log1.01945<0.0193$), a contradiction. \hfill$\square$

\subsection*{\texorpdfstring{2.6 Proof of Theorem 4}{2.6 Proof of Theorem 4}}\addcontentsline{toc}{subsection}{2.6 Proof of Theorem 4}

Fix $m>0$. A gap $\ge m$ is stronger for larger $m$, so we may assume $m\le\log k$. Fix the long axis, and let $Z(t,L)$ be the partition function of the box with time side $t$, long side $L$ and the other $D-2$ sides equal to $N$. It is symmetric in $t$ and $L$. Let $\lambda_0(L)$ be the largest eigenvalue of $T$ on the slice $L\times N^{D-2}$, $\mathcal E(L)=\log\lambda_0(L)$, and $R=N^{D-2}$.

\textbf{Step 1 (the energy is convex).} By symmetry $Z(t,L)=\sum_i\lambda_i(t)^L$, which is log-convex in $L$. Divide the logarithm by $t$ and let $t\to\infty$: $\mathcal E$ is convex. Let $f_B=\lim\mathcal E(L)/L$ and $G(L)=\mathcal E(L)-f_BL$. From $Z(t,L)\ge\lambda_0(t)^L$ one gets $\mathcal E(L)\ge f_BL$. So $G\ge0$, $G$ is convex, and it does not increase.

\textbf{Step 2 (near the cube).} Proposition 2.1 on boxes with sides between $N$ and $MN$, for fixed $M$ and $N$ large, controls $\log Z(t,L)$ up to the constant $C=\log(8D)$: with $\bar f=fN^{D-2}$, it is at most $\bar f tL+\max(t,L)\log k+C$ and at least $\bar f tL+t\log k-C$. We use $M=6$. From $\lambda_0(L)^{6N}\le Z(6N,L)$ one gets upper bounds for $\mathcal E(N)$ and $\mathcal E(6N)$, and from $Z(6N,2N)\le\lambda_0(2N)^{3N}Z(3N,2N)$ the lower bound $3N\mathcal E(2N)\ge6\bar f N^2+3N\log k-2C$. Since $f_B\le\mathcal E(6N)/6N$, we have $G(2N)\ge\mathcal E(2N)-\frac13\mathcal E(6N)$, and so $18N\,G(2N)\ge12N\log k-13C$. In the same way $\mathcal E(3N)-\mathcal E(2N)\le f_BN$ gives $\bar f\le f_B+5C/6N^2$ and then $G(N)\le\log k+C/N$. So $G(2N)>m/2$ for large $N$.

\textbf{Step 3 (averaging the colours across a cut).} For $c\in(\mathbb Z_k)^t$ let $Z_c(t,L)$ be the partition function in which, in the layer at time $s$, the bonds of the long direction that cross a fixed cut compare the colour of type ``time'' at one end with that colour shifted by $c_s$ at the other. Let $W(t,L)=k^{-t}\sum_cZ_c(t,L)$.

\begin{itemize}
\item \emph{The average is cheap when $L$ is long:} with $\rho=1-(v/u)^R$,
\end{itemize}

\[W(t,L)\ge(1-\rho^L)^t\,Z(t,L).\]

Read the box along the long axis, with transfer matrix $T'$ on the slice $t\times N^{D-2}$. In layer $s$ at most $R$ bonds of each step join two sites of type ``time''. Replacing their weights by $v$ gives a matrix $S$ that does not see the colours of layer $s$, and $0\le T'-S\le\rho T'$ entry by entry. Expand $T'^L=(S+(T'-S))^L$. Every term with a factor $S$ is unchanged by the shift, and the only other term is at most $\rho^LT'^L$. So each layer costs a factor $1-\rho^L$.
\begin{itemize}
\item \emph{Near the cube the average removes the term $k^t$:} for $M$ fixed and $N$ large, $\log W(MN,N)\le f\,MN\cdot N^{D-1}+C+N\log k$, with $f$ from Proposition 2.1. If the type outside the contours is ``time'' and all contours are small, each layer keeps an open component that winds around the long axis and has one colour. It admits no shift $c_s\ne0$. (To see it, lift the layer to its $k$-fold cover along that axis: the exterior stays connected.) So only $c=0$ contributes to that phase, and $k^{-t}$ cancels its $k^t$. Large contours are bounded as in Section 2.4.
\item $W$ is log-convex in $L$, because along the long axis it is $\sum_ip_i\lambda_i(t)^L$ with $p_i\ge0$. It is submultiplicative in $t$, because along time the averages of different layers separate and $W(t,L)=\operatorname{Tr}B^t$ with one matrix $B\ge0$.

\end{itemize}
\textbf{Step 4 (the excess falls).} \emph{If $\rho^{L_1}\le1-e^{-m/16}$ and $L_1\ge N$, then $G(L_1)\le m/2$.} Take $t$ a large multiple of $MN$ and $a(L)=\log W(t,L)-tf_BL$. This function is convex. For each $L\ge N$, $a(L)\le t(G(N)+1)$ once $t$ is large, since $W\le Z$ and $G$ does not increase. Step 3 near the cube gives $a(N)\le\frac{3m}{16}t$, if $M\ge16\log k/m$. Fix a point $L_2$ far beyond $L_1$; the chord from $N$ to $L_2$ gives $a(L_1)\le\frac{4m}{16}t$. The first bound of Step 3 gives $a(L_1)\ge t(G(L_1)-\frac m{16})$. So $G(L_1)\le\frac{5m}{16}$.

Since $\rho^L\le e^{-L(v/u)^R}$, the length $L_1=N+\lceil B(u/v)^R\rceil$ with $B\ge-\log(1-e^{-m/16})$ is enough. Moreover $\epsilon'\le1$ gives $u/v\ge2$, so $N\le(u/v)^R$ and $L_1\le(B+2)(u/v)^R$.

\textbf{Proposition 2.6 (crossing, after [G24, Theorem 3]).} \emph{Given $m>0$ and $A\ge0$ there are $N_0$ and $K_0$ as follows. For each $L\ge N$ let $(\lambda_i(L))_i$ be a finite family of numbers $\ge0$ with largest element $e^{G(L)}$, $0\le G(L)\le A$, such that $\sum_i\lambda_i(L)^t=\sum_i\lambda_i(t)^L$ for $t,L\ge N$, and with this sum $\le e^{AN}$ at $t=L=N$. Suppose $N\ge N_0$, $G(2N)>m/2$ and $G(L_1)\le m/2$ for some $L_1\ge N$. Then for some $L$ with $N\le L\le K_0L_1$ a second element of the family is larger than $e^{-m}e^{G(L)}$.}

\emph{Proof.} Otherwise there are counterexamples with $N\to\infty$ and $K_0\to\infty$. As in Step 1, $G$ is convex and does not increase.

\emph{Elementary estimates} (\texttt{Arreglo.\allowbreak lean}: \texttt{caida}, \texttt{hay}, \texttt{cruza}, \texttt{Punto}). Let $C_0\ge2$ be an integer with $A\le(C_0-1)m$. If $N\le s\le t$, $G(t)\le m/2$ and $tG(t)\ge1$, then

\[\tfrac m2(t-s)-\log4\le C_0t\,(G(s)-G(t)).\tag{6}\]

Indeed, by the symmetry and the gap at the length $C_0t$,

\[e^{C_0tG(t)}\le\sum_i\lambda_i(C_0t)^t\le e^{tG(C_0t)}+e^{-\frac m2(t-s)}\sum_i\lambda_i(C_0t)^s .\]

The first term on the right is at most half of the left side, because $G(C_0t)\le G(t)$ and $C_0\ge2$. The last sum is $\sum_i\lambda_i(s)^{C_0t}\le2e^{C_0tG(s)}$, by the gap at the length $s$ and $\sum_i\lambda_i(s)^N\le e^{As}$.
Let $R_0>2N$ be the first length with $G\le m/2$. By (6) with $t=2s$, $G$ falls by at least $m/(8C_0)$ each time a large length doubles while $tG(t)\ge1$. This can happen only a bounded number of times, so $TG(T)\le1$ for some $T\ge R_0$ that is at most a constant (depending on $m$ and $A$) times $L_1$. Take the least such $T$. It is larger than $R_0$ for large $N$, because by convexity $G$ cannot fall from above $m/2$ to below $1/N$ in one step. So (6) applies with $t=T-1$ and $s=T-1-i$, and gives $TG(T-1-i)\ge ci-c'$ with $c=m/2C_0$. Convexity also gives $TG(T+j)\le1+4A|j|$ for $|j|\le T/4$.

\emph{The limit.} Pass to a subsequence along which $TG(T+j)\to g_j$ for every integer $j$. Let $\tau\ge\tau_0=1+A/m$. The gap at the lengths $T+j$ gives

\[\sum_i\lambda_i(\lceil\tau T\rceil)^{T+j}=\sum_i\lambda_i(T+j)^{\lceil\tau T\rceil}\to e^{\tau g_j}.\]

This is the only use of the gap in the limit argument. All uses of the gap, here and in (6), are at lengths up to a constant times $L_1$, which is why a window is enough. The left side makes sense for complex $j$ and is locally bounded. Its limit $\Phi_\tau$ is entire, of exponential growth, with $\Phi_\tau(j)=e^{\tau g_j}$. A bounded family is determined by its moments, so $\Phi_{\tau+\sigma}=\Phi_\tau\Phi_\sigma$ for all real $\tau,\sigma\ge\tau_0$. The order of $\Phi_\tau$ at a point is then an integer that is additive in the real variable $\tau$, so it is $0$. An entire function without zeros and of exponential growth is the exponential of an affine function. So $g_j$ is affine in $j$. It lies in $[0,1]$ for $j\ge0$, hence it is constant. This contradicts $g_{-1-i}\ge ci-c'$. \hfill$\square$

\textbf{Conclusion.} Apply Proposition 2.6 to $\lambda_i(L)e^{-f_BL}$, with $A=\log k+2C$ and the length $L_1$ of Step 4. Some $L$ with $N\le L\le K_0L_1$ has gap below $m$, which is (4') with $K=K_0(B+2)$. \hfill$\square$

\textbf{An explicit length (observation, without proof here).} Theorem 4 without the bound (4') was first obtained in a companion note, for $u=1$, $v=q=\epsilon$ and $\epsilon$ as in (5), with the same average over colours followed by reflection positivity and a Peierls argument in place of Proposition 2.6. Reading its constants suggests that for $m\le1$ and large $N$ the gap is below $m$ at some $L\le8X\log X$ with $X=\epsilon^{-N^{D-2}}$. This is not in Lean and nothing here depends on it.

\textbf{What is not explicit in the Lean proof, and why.} The exponential $(u/v)^{N^{D-2}}$ comes from Step 3 and is explicit. $K_0$ and $N_0$ come from Proposition 2.6, whose proof is by contradiction with a limit and gives no rate. A quantitative version should be possible (count zeros of $\Phi_\tau$ in a disc of radius of order $1/m$ instead of in the whole plane), but we have not done it.

\section*{\texorpdfstring{3. Proof of Theorem 2}{3. Proof of Theorem 2}}\addcontentsline{toc}{section}{3. Proof of Theorem 2}

\emph{Counting.} The type is constant on the box. A layer perpendicular to $j$ is a torus of dimension $D-1\ge2$ with $v=V/n_j$ sites. A flat $\mathbb Z_2$ field on it is the gradient of a sign field, unique up to a global sign, times one of $2^{D-1}$ holonomies. So there are $2^{v+D-2}$ flat fields, and the $n_j$ layers are independent. This gives $2^{V+(D-2)n_j}$ for type $j$, which is 1.

\emph{Spectrum.} Different types do not communicate, so $T_A$ is a direct sum. If $j$ is the time direction, the slice is one layer and successive slices are not coupled. $T$ is the all-ones matrix on the $2^{|A|+D-2}$ flat fields. It has rank one, and its eigenvector is uniform. If $j$ is not the time direction, the field on the time links is a gauge transformation and the plaquettes containing time say that the next slice is the transformed one. So $T=\sum_gU_g$ over the $2^{|A|}$ sign fields $g$ on the slice. This is $2^{|A|}$ times the projection on gauge-invariant functions. In each of the $n_j$ layers the slice is a torus of dimension $D-2$ (a ring if $D=3$), and the invariant functions are the functions of its $2^{D-2}$ holonomies. The eigenvalue is $2^{|A|}$ with multiplicity $(2^{D-2})^{n_j}$. Hence $T_A\ge0$, $\lambda_0=2^{|A|+D-2}$ is simple and the next eigenvalue is $2^{|A|}$. This gives (P) and 2, and (V) follows from 1.

\emph{Independence.} The vacuum is uniform on the flat fields of the slice, a torus of dimension $D-1\ge2$. Fix a holonomy and a flat field $h$ with that holonomy. The other flat fields with the same holonomy are $h$ times the gradient of a sign field $\sigma$, and $\sigma$ may be taken uniform. In a box $B_i$ that does not wrap, $h$ is the gradient of some $\tau_i$, so the field on $B_i$ is the gradient of $\sigma\tau_i$. The restrictions of $\sigma$ to two disjoint boxes are independent and uniform, hence so are the two gradients, with a law that does not depend on the holonomy. This is 3.

\emph{Infinite volume.} A Gibbs state lives on allowed configurations, so the type is constant, and an extremal state has one type. Given the type, layers are independent. In an infinite layer every flat field is a gradient. Outside a box it fixes the signs up to one global sign, since the complement of the box in the layer is connected, and inside the signs are uniform. So the law on a fixed region is the same for every exterior once the box is large, and the state of each type is unique. This is 4.

\emph{Point 5.} The factor $2^V$ cancels in $w$. What is left is Example 1.1 with $k=4$. \hfill$\square$

\section*{\texorpdfstring{4. The complement}{4. The complement}}\addcontentsline{toc}{section}{4. The complement}

Two consequences of (1) are used below. A gap $\ge m$ on $A$ gives, for $t\ge s$,

\[\varepsilon(t;A)\le e^{-m(t-s)}\varepsilon(s;A)\le e^{-m(t-s)+\psi(s,A)}.\tag{2}\]

Also $\psi(n)/n_i$ is non-increasing in $n_i$, because $(\sum\lambda^p)^{1/p}$ is. $\hfill(3)$

\subsection*{\texorpdfstring{4.1 The recursion (due to others)}{4.1 The recursion (due to others)}}\addcontentsline{toc}{subsection}{4.1 The recursion (due to others)}

For a box $n$ let $D_in$ have side $i$ doubled and $d_i(n)=2\varphi(n)-\varphi(D_in)=2\psi(n)-\psi(D_in)\ge0$. Put $w_K=d_4(2K,2K,2K,K)$, so (4) reads $w_{N/2}\le\log1.01945$. Let $g(x)=-\log(1-\frac12(e^x-1)^2)$ and $\rho(w)=g(2C+c)$ with $a=g(w)$, $B=2w+a$, $b=g(B)$, $C=2B+b$, $c=g(C)$.

\textbf{Lemma 4.1.} $w_{2K}\le\rho(w_K)$ whenever $\rho(w_K)$ is defined; this holds for $w_K\le0.0193$. If $w_K\le0.0193$ then $w_{2^iK}\le w_K\,r^{2^i-1}$ with $r\le e^{-0.24}$.

\emph{Proof.} Let $q_l$ be the normalised eigenvalues of $T_A^{n_i}$ and $P=\sum q_l^2=e^{-d_i(n)}$. Then

\[1-e^{-d_i(D_in)}=\sum_{l\ne l'}\frac{q_l^2q_{l'}^2}{P^2}\le\frac12\Big(\frac{1-P}{P}\Big)^2,\]

so $d_i(D_in)\le g(d_i(n))$. Also $d_i(D_jn)=2d_i(n)+d_j(D_in)-2d_j(n)\le2d_i(n)+d_j(D_in)$. By symmetry and these two rules, with $M=2K$: $d_1(M,M,M,M)\le a$; $d_2(2M,K,M,M)\le B$ and $d_2(2M,M,M,M)\le b$; $d_3(2M,2M,K,M)\le C$ and $d_3(2M,2M,M,M)\le c$; $d_4(2M,2M,2M,K)\le2C+c$ and $w_M=d_4(2M,2M,2M,M)\le g(2C+c)$. The power series of $\rho$ has non-negative coefficients and starts at order 2, so $\rho(w)/w^2$ is non-decreasing. Numerically $\rho(0.0193)/0.0193=0.78644\ldots<e^{-0.24}=0.78662\ldots$. Iterating gives the claim. \hfill$\square$

\subsection*{\texorpdfstring{4.2 Proof of Theorem 3}{4.2 Proof of Theorem 3}}\addcontentsline{toc}{subsection}{4.2 Proof of Theorem 3}

\textbf{Step 1.} \emph{$\psi(n)\le S\max n+C_*$ if all sides are in $[s,X]$.} Induct on the number $k$ of sides different from $s$. If $k=0$, $\psi\le C_1s^4$. Otherwise let $y$ be the largest side and $A$ the rest. By (1) and (2), $\psi\le yS+\log(1+e^{u})$ with $u=-m(y-s)+\psi(s,A)$. The box $(s,A)$ has one more side equal to $s$ and maximum $\le y$, so $\psi(s,A)\le Sy+C_{k-1}$, and $u\le ms+C_{k-1}$ since $S\le m$. So $C_k=C_{k-1}+ms+\log2$ works.

\textbf{Step 2.} Let $x=1-\delta/2$. Let $(a,b,t)$ be a slice with largest side $t$, and $L=\lceil t/x\rceil\le X$. Reading the box $(a,b,t,L)$ in two directions,

\[L\,E(a,b,t)\le\psi(a,b,t,L)=t\,E(a,b,L)+\log(1+\varepsilon(t;a,b,L)).\]

By (2) and Step 1, $\varepsilon\le\exp(-m(t-s)+SL+C_*)$. Since $L\le t/x+1$ and $S/x\le(1-\delta/2)m$, this is at most $e^{C'-\delta mt/2}$.

\textbf{Step 3.} Start from $t_0=N$ and iterate $t_{i+1}=\lceil t_i/x\rceil$ up to the last $t_J\le X$, so $t_J\ge(X-1)/2$. The $t_i$ are increasing integers, so

\[N\,E(\tfrac N2,N,N)\le\frac{2N^2S}{X-1}+\frac{e^{C'-\delta mN/2}}{1-e^{-\delta m/2}}.\]

\textbf{Step 4.} Read $(\frac N2,N,N,N)$ with time $N$: $\psi=N\,E(\frac N2,N,N)+\log(1+\varepsilon)$ with $\varepsilon\le e^{-m(N-s)+SN+C_*}\le e^{C'-\delta mN}$. Finally $w=2\psi(\frac N2,N,N,N)-\psi(N,N,N,N)$ and $\psi\ge0$. \hfill$\square$

\subsection*{\texorpdfstring{4.3 Remarks}{4.3 Remarks}}\addcontentsline{toc}{subsection}{4.3 Remarks}

\textbf{Counting levels.} For $D=4$ under (P) and (V), (4) at some even $N$ is equivalent to exponential decay of $\psi/V$ in the shortest side; this is essentially SYLforge's Theorem 2 with the recursion above. It also follows from a level count, a variant of arhancanli's Theorem 2: (4) holds for some $N$ if there are $m>0$, $\eta<\frac12$ and arbitrarily large even $N$ such that the slice $N^3$ has gap $\ge m$ and at most $e^{\eta Nx}$ excited levels with $-\log(\lambda_i/\lambda_0)\le x$, for all $x\ge m$. Indeed, with $t=N/2$, $\varepsilon(t;N^3)\le t\int_m^\infty e^{-tx+\eta Nx}dx\le\frac1{1-2\eta}e^{-(\frac12-\eta)Nm}\to0$ and $w\le2\log(1+\varepsilon)$. In Example 1.1, $\eta\to1$.

\textbf{Positive weights in $D=2$.} Let the bond matrix $b$ be the same in both directions, symmetric, positive semidefinite and with entries $>0$, and let $\Delta=\log\max\frac{b(x,y)\,b(x',y')}{b(x,y')\,b(x',y)}$. \emph{Then $0\le2E(L)-E(2L)\le\Delta$ and $E(L)\le\Delta$ for all $L$.} Cut two rings of length $L$ at one bond and reconnect them into one ring of length $2L$: in each time step the weight changes by a factor of the form in $\Delta$, so $\lambda_0(L)^2\le e^\Delta\lambda_0(2L)$. The lower bound is (3). Summing $2^{-i-1}(2E(2^iL)-E(2^{i+1}L))$ gives $E(L)\le\Delta$, since $E(L)/L\to0$. If a uniform gap $m>\Delta$ holds, then $E\le\Delta<m$ is the hypothesis of the two-dimensional version of Theorem 3 (same proof), and the test passes. If $b$ is positive definite, no comparison of $m$ with $\Delta$ is needed: by [G24, Theorem 1(b)] any uniform gap $m>0$ gives $E(L)\to0$, so there is no counterexample of this kind in $D=2$. We have since proved this last statement in Lean, for a gap on all large rings; those files are not in the published folder, and nothing in this paper depends on them.

\section*{\texorpdfstring{5. Lean and numerical checks}{5. Lean and numerical checks}}\addcontentsline{toc}{section}{5. Lean and numerical checks}

\textbf{Theorems 1 and 4} are proved in Lean 4 with Mathlib for the class (0), with no hypothesis left and no \texttt{sorry}; the reported axioms are \texttt{propext}, \texttt{Classical.\allowbreak choice} and \texttt{Quot.\allowbreak sound}. \textbf{To check that the formal statement says what we mean, one file is enough:} \texttt{lean/\allowbreak YP23/\allowbreak Q/\allowbreak Enunciado.\allowbreak lean}, in \url{https://github.com/Jehu-Lara/yang-mills/tree/main/YP23}. It states both theorems (\texttt{enunciado}) using only Mathlib and four short definitions: the weight of a bond, the next site, $Z$ and the transfer matrix. It also contains the example with quadratic form $-8$ of Section 2 (\texttt{no\_\allowbreak siempre}). Lean checks the proof, not the definitions, and no human has read the files.

\begin{center}\small\begin{tabular}{p{0.6\linewidth}p{0.32\linewidth}}\hline
\textbf{Statement} & \textbf{Theorem}\\\hline
Points 1 and 2 of Theorem 1 for $\epsilon'\le\epsilon_0(D,k)$; on large cubes $\lvert E-\log k\rvert\le1/(3N)$ & \texttt{clase}, \texttt{completo}\\
Point 3, for every even $N$; $e^w\ge\frac32k^N$ for large even $N$ & \texttt{Pares.\allowbreak todo\_\allowbreak par}, \texttt{caja\_\allowbreak grande}\\
Theorem 1 in one statement & \texttt{Pares.\allowbreak teorema1}\\
Theorems 1 and 4 with one $\epsilon_0$ & \texttt{Largas.\allowbreak teorema1\_\allowbreak largas}\\
No gap is common to all slices & \texttt{Largas.\allowbreak sin\_\allowbreak comun}\\
Proposition 2.6 & \texttt{Cruce.\allowbreak cruce}\\
The compass model, $\beta\ge776$ ($D=3$) and $\beta\ge2820$ ($D=4$) & \texttt{compas3}, \texttt{compas4}\\
\hline\end{tabular}\end{center}

The Lean proof is not a transcript of Section 2. It uses no cluster expansion: Steps d, f, 5 and 10 compare the logarithms of two partition functions by induction and an interpolation in the activity. Bounding ratios of partition functions by induction is Dobrushin's method, which we know only through arXiv:1209.4035. The condition is weaker than (5): $a\le e^{-(3+D\log3+\tau_0)}$ is enough. The file \texttt{lean/\allowbreak MAPA.\allowbreak md} says where each step is.

\textbf{Other results.} Example 1.1 is formalized in \texttt{lean/\allowbreak MA23/\allowbreak Rigido.\allowbreak lean}, without (V) and the formula for $E$. The inequality of Theorem 3 is in \texttt{lean/\allowbreak MA23/\allowbreak Reciproco.\allowbreak lean} for abstract functions $\psi,E,\varepsilon$ that satisfy the trace identity and the gap bound. \emph{Not in Lean:} property (V) in Theorem 1, which is elementary and is not used by the formal statements; Proposition 1.2, Theorem 2, the observations marked as such, and values of $K$ and of the smallest $N$ in Theorem 4.

\textbf{Programs.} The folder \texttt{programas/\allowbreak } tests identities and inequalities on small cases; the list is in \texttt{lean/\allowbreak MAPA.\allowbreak md}. They are not part of the proofs. On slices up to $2\times4$ ($D=3$, $k=2$, $\epsilon\le0.05$), far outside the range of Theorem 1, the computed gap is between $0.683$ and $0.693$.

\section*{\texorpdfstring{6. Open questions}{6. Open questions}}\addcontentsline{toc}{section}{6. Open questions}

\textbf{A gap on all slices.} Suppose the gap is $\ge m$ on all slices with sides $\ge s_0$ and the weights are strictly positive. Does it follow that $E$ is bounded on cubes? If so, for one symmetric positive definite weight on all bonds, [G24] gives $E\to0$ exponentially and the box test passes in all large boxes. With weights 0 and 1 it does not follow: [G24, Example 12] has gap $\min(n_1,n_2)\log k$ and excess $(n_1+n_2)\log k$ on every slice, for $D=3$. None of this concerns gauge theories, whose weights sit on plaquettes.

\textbf{A unique infinite-volume state.} The model of Theorem 1 has many Gibbs states. Does a uniform gap on cubes together with a unique infinite-volume state force $E\to0$? Without axis symmetry it does not. Take $D=3$ and, on each layer perpendicular to time, a flat $\mathbb Z_2$ gauge field, with no coupling between layers. A flat field on the $a\times b$ torus is the gradient of a spin field, up to a global sign, times one of four holonomies. So $Z(t,a,b)=2^{t(ab+1)}$, $T$ has rank one and $E=\log2$ on every slice, while the infinite-volume state is unique. With axis symmetry Theorem 2 comes close, but the type is visible and gives $D$ states. Positive weights are also open there.

\textbf{A sharper length.} For small $q>0$, is a length of the order of the correlation length of one layer enough in Theorem 4, as for $q=0$? Small cases suggest it. We have not proved it.

Companion notes by the same AI model, unpublished, used only for the observations marked as such.

The parts we actually read are given in parentheses. The original OpenAI manuscript was not read; it is cited through Tasaki's exposition.

\end{document}